\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Continuity at the threshold for one-dimensional percolation with couplings at the powers of two},pdfauthor={Yan Ru Pei},pdfkeywords={long-range percolation, continuity of the phase transition, two-ghost inequality, isoperimetry on the cube, renormalization}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate]{itemsep=2pt,topsep=4pt}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\cl}{\mathcal C}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\paperdoi}{10.5281/zenodo.25595370}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Continuity at the threshold for one-dimensional\\percolation with couplings at the powers of two}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{Version 2, December 24, 2026\\[3pt]\small\href{https://doi.org/\paperdoi}{\texttt{https://doi.org/\paperdoi}}}

\begin{document}
\maketitle

\begin{abstract}
In independent percolation on \(\Z\), join \(x\) and \(y\) with probability \(1-e^{-\lambda J_{|x-y|}}\), where \(\sum_nJ_n<\infty\). Bäumler and Hutchcroft conjectured that there is no infinite cluster at the critical value \(\lambda_c\) if \(n^2J_n\to\infty\). We show that large enough couplings at the distances \(2^j\) alone can give this, even if \(J_n=0\) at all other distances. An example is \(J_n=(j+1)2^{-j}\) for \(n=2^j\). More generally, write \(J_{2^j}=2^{-j}u_j\). If \(J\) lives on the powers of two and \(u_j\) is bounded, the transition, if there is one, is discontinuous. We prove continuity if \(u_j\) grows at least like \(j^a\) for some \(a>0\), under a bound on the total coupling between neighbouring blocks along a sequence of scales, and also for regular sequences that grow at least like a fixed power of \(\log j\), up to \(u_j=2^{(1-\sigma)j}\) with \(0<\sigma<1\). The proof uses the coupling at each single distance to show that two large clusters coincide, combines this with an isoperimetric inequality on the cube of binary digits, and then renormalizes at a slightly smaller value of \(\lambda\). Apart from standard inequalities it is self-contained.
\end{abstract}

\section{Introduction}

\subsection{Results}

Let \(J=(J_d)_{d\ge1}\) with \(J_d\ge0\) and \(\sum_dJ_d<\infty\). For \(\lambda\ge0\) open each pair \(\{x,y\}\subset\Z\) independently with probability \(1-\exp(-\lambda J_{|x-y|})\), and let
\[
 \theta(\lambda)=\Pp_\lambda(0\leftrightarrow\infty),\qquad \lambda_c=\inf\{\lambda:\theta(\lambda)>0\},\qquad \Phi(N)=\sum_{d\ge1}\min(d,N)J_d .
\]
The sum of \(J_{|x-y|}\) over the pairs with \(x\) in an interval of \(N\) points and \(y\) to the right of it is \(\Phi(N)\).

If \(J_d\) is of order \(d^{-2}\), the transition is discontinuous \cite{AN}. It is continuous, that is \(\theta(\lambda_c)=0\), if \(J_d\ge cd^{-s}\) with \(s<2\) \cite{Be}. Hutchcroft \cite[Theorem~1.2]{Hu} proved this, with a power law for the cluster size, if there are \(\gamma\in(\frac12,1)\) and \(c>0\) such that for every small \(\eps>0\) at least \(c\eps^{-\gamma}\) distances \(d\) have \(J_d\ge\eps\). Bäumler and Hutchcroft \cite[pp.~3 and~5]{BH} conjectured that \(\theta(\lambda_c)=0\) whenever
\begin{equation}\label{eq:heavy}
 d^2J_d\longrightarrow\infty .
\end{equation}
In \cite{P3} this was proved for regular kernels and for some irregular ones. All these results use lower bounds on \(J_d\) at many distances. In Hutchcroft's theorem these can be the powers of two, but then \(J_{2^j}\) has to decay slowly in \(j\), for example like \(j^{-b}\) with \(1<b<2\). Here we use only the couplings at the powers of two, and they may decay exponentially in \(j\). Write
\[
 u_j=2^jJ_{2^j}.
\]

\begin{theorem}\label{thm:power}
Let \(\alpha,a>0\). Suppose that \(u_j\ge\alpha j^a\) for all large \(j\), and that \(\Phi(2^k)\le k^{1+a}/\alpha\) for infinitely many \(k\). Then \(\lambda_c<\infty\), and if \(\theta(\lambda)>0\), then \(\theta(\lambda')>0\) for some \(\lambda'<\lambda\). In particular \(\theta(\lambda_c)=0\).
\end{theorem}

For example, let \(J_d=(j+1)2^{-j}\) for \(d=2^j\), \(j\ge0\), and \(J_d=0\) for all other \(d\). Then \(\Phi(2^k)\) is of order \(k^2\), and the theorem applies with \(a=1\). Condition \eqref{eq:heavy} fails, since most couplings vanish.

The second theorem asks for regularity, and in return allows much smaller and much larger couplings.

\begin{theorem}\label{thm:regular}
Let \(\eta\in(0,1)\) and \(A\ge0\), and suppose that there are \(\alpha>0\) and \(j_0\ge3\) such that for all \(j\ge i\ge j_0\)
\begin{enumerate}[label=(\alph*)]
\item \(u_j\ge\alpha(\log j)^{5+(A+12)/\eta}\),
\item \(J_{2^j}\le\alpha^{-1}2^{-\eta(j-i)}J_{2^i}\),
\item \(\Phi(2^j)\log\Phi(2^j)\le\alpha^{-1}\,j\,(\log j)^A\,u_j\).
\end{enumerate}
Then \(\lambda_c<\infty\), and if \(\theta(\lambda)>0\), then \(\theta(\lambda')>0\) for some \(\lambda'<\lambda\). In particular \(\theta(\lambda_c)=0\).
\end{theorem}

\begin{corollary}\label{cor:examples}
Let \(J_{2^j}=2^{-j}u_j\) for \(j\ge1\), and \(J_d=0\) for all other \(d\). Then \(\theta(\lambda_c)=0\) if, for large \(j\), \(u_j\) is one of the following:
\[
 (\log j)^\kappa\ \ (\kappa>18),\qquad j^a\ \ (a>0),\qquad \exp\bigl((\log j)^\kappa\bigr)\ \ (\kappa>1),\qquad 2^{(1-\sigma)j}\ \ (0<\sigma<1).
\]
\end{corollary}

\begin{proof}
In the first three cases \(\Phi(2^j)\) is at most of order \(ju_j\), and (b) holds for every \(\eta<1\). In the first two cases \(\log\Phi(2^j)\) is of order \(\log j\), so (c) holds with \(A=1\). In the third \(\Phi(2^j)\) is of order \(ju_j(\log j)^{1-\kappa}\) and \(\log\Phi(2^j)\) of order \((\log j)^\kappa\), so again \(A=1\). In the second and third case (a) is clear. In the first take \(\eta=13/(\kappa-5)<1\), so that \(5+13/\eta=\kappa\). In the last case \(J_{2^j}=2^{-\sigma j}\), \(\Phi(2^j)\) is of order \(u_j\) and \(\log\Phi(2^j)\) of order \(j\), so \(\eta=\sigma\) and \(A=0\).
\end{proof}

Other couplings may be added as long as the conditions on \(\Phi\) are kept. They enter in no other way. In both theorems \(\Phi(N)/\log N\to\infty\). The part \(\lambda_c<\infty\) is therefore contained in a criterion of Wang, Li, Chen and Yao \cite[Supplement, (S47)]{WLCY}, but it also follows from our proof.

\begin{remark}[A small perturbation of the inverse square]
Let \(J_d=d^{-2}\), and add \(\eps(j+1)2^{-j}\) to \(J_{2^j}\) for every \(j\ge0\). If \(\eps=0\) then \(\theta(\lambda_c)>0\) \cite{AN}. For every \(\eps>0\) Theorem~\ref{thm:power} applies with \(a=1\), and \(\theta(\lambda_c)=0\).
\end{remark}

\subsection{What is left}

If \(\liminf_N\Phi(N)/\log N<\infty\), then the transition, if there is one, is discontinuous \cite[Corollary~1.2]{PJ}. If \(J\) lives on the powers of two, this covers all bounded sequences \(u_j\). So two ranges are left for regular couplings at the powers of two. The first is growth of \(u_j\) that is slower than a fixed power of \(\log j\). The second consists of couplings \(J_{2^j}\) that decay more slowly than \(2^{-\eta j}\) for every \(\eta>0\), but too fast for Hutchcroft's theorem \cite[Theorem~1.2]{Hu}. That theorem gives \(\theta(\lambda_c)=0\) for \(J_{2^j}=j^{-b}\) with \(1<b<2\). Its hypothesis fails for every \(b\ge2\), because only about \(\eps^{-1/b}\) distances have \(J_d\ge\eps\). We have not tried to optimize the power \(18\) in Corollary~\ref{cor:examples}. But the proof as written needs at least that \(u_j/(\log j)^2\to\infty\); see Remark~\ref{rem:limit}. On the hierarchical lattice two neighbouring blocks are joined only by edges of their own scale, and the coupling between two blocks of length \(2^j\) plays the role of \(u_j\). Its critical growth is \(\log j\): under mild regularity the transition, if there is one, is discontinuous if this coupling is of order \(\log j\), and continuous if it is of larger order \cite[Theorem~1.1]{BH}. On \(\Z\) shorter edges near the common end of two blocks can join them as well. The case that \(u_j\) is unbounded but grows more slowly than the powers of \(\log j\) in Corollary~\ref{cor:examples} is not treated here. For general \(J\) we do not know whether \(\Phi(N)/\log N\to\infty\) implies \(\theta(\lambda_c)=0\). A simple kernel to which our results do not apply has \(J_d=2^{-i}\) at \(d=2^{2^i}\), \(i\ge1\), and \(J_d=0\) otherwise. It has too few distances for the argument with binary digits. On \(\Z^r\) with \(r\ge2\) the situation is different: there \(\theta(\lambda_c)=0\) for every summable translation-invariant kernel whose support generates a group of rank at least two, by a preprint of Demin \cite{De}.

\subsection{The idea}

Suppose that \(\theta(\lambda)>0\). The danger is that several clusters of positive density live in every long interval \(I=[1,N]\). We exclude this for a suitable \(N\) in two steps.

First, fix a distance \(d=2^i\) and consider the pairs \(x,x+d\) in \(I\) such that both points lie in large clusters. The two clusters are the same, up to a small probability, because \(J_d\) alone would otherwise join them. This is the content of the two-ghost inequality of Hutchcroft \cite{Hu}, and Lemma~\ref{lem:ghost} is a version of it. It gives no information about connections inside \(I\). For this we remove a part of the coupling \(J_d\) and compare the mean excess of the graph, that is edges minus vertices plus components, at two scales. This comparison goes back to Bhattacharya \cite{Bh} for Ising chains and was used for percolation in \cite{P2,P3}. It needs a scale \(N\) at which the excess is regular, and such scales are found by averaging.

Second, write the points of a block in binary. A change of one digit moves a point by a distance \(2^i\), so the points form a cube whose edges are pairs as above. A set that contains a positive proportion of an \(m\)-dimensional cube, but at most half of it, has at least of the order of \(2^m/\sqrt m\) neighbours. So if the number of these pairs that are not connected in \(I\) is much smaller than \(2^m/\sqrt m\), then one cluster of \(I\) contains most of the points of the block that lie in large clusters. This is first done for short blocks, where a site percolation argument on the cube is needed in addition, and then for longer ones.

The event found in this way depends on finitely many edges, so its probability is still close to \(1\) for some \(\lambda'<\lambda\). A renormalization below \(\lambda\), again along the digits, gives \(\theta(\lambda')>0\). The strategy of excluding a positive density at \(\lambda_c\) by a finite-volume criterion goes back to Berger \cite{Be}.

In \cite[Theorem~1.4]{P3} Theorem~\ref{thm:power} was proved under the additional assumption \eqref{eq:heavy}, with a cube argument in which the points were blocks and \eqref{eq:heavy} was used inside them. Lemma~\ref{lem:ghost} replaces this assumption. Under \eqref{eq:heavy} some of the sequences in Corollary~\ref{cor:examples} were also treated in \cite[Theorems~1.3 and~6.1]{P3}, for example \(u_j=\exp((\log j)^\kappa)\) with \(1<\kappa<2\). Theorem~\ref{thm:regular} settles the second open example in \cite[Section~8]{P3}, where \(u_j=\exp((\log j)^2)\) or \(u_j=2^{j/2}\), and \(J_n=n^{-2}\log\log n\) at the other large distances. We have not found Theorems~\ref{thm:power} and~\ref{thm:regular} in the literature. If there are large couplings at other distances as well, some cases of Theorem~\ref{thm:regular} are known. For example, if \(J_{2^j}=2^{-\sigma j}\) and \(J_d=d^{-1-\sigma}\) at the other distances, with \(0<\sigma<1\), then \(\theta(\lambda_c)=0\) also follows from \cite{Be} and from \cite[Theorem~1.2]{Hu}.

\subsection{Organization}

Section~\ref{sec:inputs} collects the inputs, and Section~\ref{sec:cube} treats random sites on the cube. Section~\ref{sec:criterion} contains a criterion for percolation below \(\lambda\), Proposition~\ref{prop:criterion}, in terms of estimates at arbitrarily large scales, and a proof that \(\lambda_c<\infty\), Corollary~\ref{cor:finite}. Section~\ref{sec:distance} contains the estimate at a single distance. Sections~\ref{sec:power} and~\ref{sec:regular} choose the scales and prove the two theorems.

\paragraph{Version 1.} The first version of this paper listed as open all regular couplings at the powers of two for which \(J_{2^j}\) decays more slowly than \(2^{-\eta j}\) for every \(\eta>0\). This overlooked \cite[Theorem~1.2]{Hu}, which covers a part of them, for example \(J_{2^j}=j^{-b}\) with \(1<b<2\). The introduction has been corrected, and its remarks on known and open cases have been made more precise. The theorems and proofs are unchanged.

\section{Inputs}\label{sec:inputs}

\subsection{Conventions}

Logarithms without a base are natural. A \emph{kernel} is a sequence \(K=(K_d)_{d\ge1}\) with \(K_d\ge0\) and \(\sum_dK_d<\infty\). Let \(G_K\) be the random multigraph on \(\Z\) in which the pairs \(\{x,y\}\) carry independent Poisson numbers of edges with means \(K_{|x-y|}\). Its clusters are those of percolation with probabilities \(1-\exp(-K_{|x-y|})\). Write \(\Pp_K\) for its law and \(\cl_x\), or \(\cl_x^K\), for the cluster of \(x\). For an interval \(I\), ``\(x\leftrightarrow y\) in \(I\)'' means that \(x\) and \(y\) are connected in the graph induced on \(I\), and a \emph{cluster of} \(I\) is a cluster of this graph.

\subsection{The excess}

Let \(q_K(N)\) be the expectation of \(\#\text{edges}-\#\text{vertices}+\#\text{components}\) for the graph induced by \(G_K\) on \([1,N]\), with \(q_K(0)=0\).

\begin{lemma}\label{lem:excess}
Let \(K\) be a kernel. The limit \(p_K=\lim_Nq_K(N)/N\) exists, and \(c_K(N)=Np_K-q_K(N)\) is nonnegative, nondecreasing in \(N\) and at most \(\sum_d\min(d,N)K_d\). If \(0\le U\le K\), \(H=K-U\) and \(K^u=H+uU\), then
\begin{align*}
 q_K(N)-q_H(N)&=\int_0^1\sum_{1\le i<l\le N}U_{l-i}\,\Pp_{K^u}(i\leftrightarrow l\text{ in }[1,N])\,\dd u,\\
 p_K-p_H&=\int_0^1\sum_dU_d\,\Pp_{K^u}(0\leftrightarrow d)\,\dd u.
\end{align*}
\end{lemma}

\begin{proof}
This is \cite[Lemma~2.1]{P2}, and we recall the proof. The number of edges minus the rank, that is \(\#\text{edges}-\#\text{vertices}+\#\text{components}\), is a supermodular and nondecreasing function of the set of edges. The edges inside \([1,N]\) and inside \([2,N+1]\) have those inside \([2,N]\) in common, and their union consists of edges inside \([1,N+1]\). So \(q_K(N+1)+q_K(N-1)\ge2q_K(N)\), and the increments of \(q_K\) are nondecreasing. They are bounded, since \(q_K(N)\le N\sum_dK_d\). So \(p_K\) exists and is the supremum of the increments, and \(c_K\) is nondecreasing with \(c_K(0)=0\). Cut a long interval into blocks of \(N\) points. Without the edges between different blocks the excess is additive, each edge adds at most \(1\), and there are on average at most \(\sum_d\min(d,N)K_d\) such edges per block. This gives the upper bound for \(c_K(N)\). A new edge raises the excess by \(1\) if its ends are already connected, and by \(0\) otherwise. This gives the first formula. The second follows if we divide by \(N\) and let \(N\to\infty\), by dominated convergence.
\end{proof}

\subsection{Two large clusters}

\begin{lemma}\label{lem:ghost}
Let \(K\) be a kernel, \(d\ge1\) with \(K_d>0\), \(p=1-\exp(-K_d)\) and \(M>0\). The probability that \(0\) and \(d\) lie in different clusters of \(G_K\) with at least \(M\) points each is at most \(11\,(pM)^{-1/2}\).
\end{lemma}

Both clusters may be infinite. So for \(M\to\infty\) the lemma shows that \(0\) and \(d\) are almost surely not in two different infinite clusters. For more general graphs, and if one of the two clusters is finite, such a bound is part of the two-ghost inequality of Hutchcroft \cite[Theorem~3.1]{Hu}, whose method goes back to Aizenman, Kesten and Newman \cite{AKN}. We give a short proof for our case along the same lines.

\begin{proof}
Cluster sizes are integers and the bound decreases in \(M\), so we may assume that \(M\) is an integer. We may also assume that \(pM\ge1\). Put \(h=1/M\) and \(\varphi(t)=1-e^{-ht}\), so that \(\varphi(t+t')=\varphi(t)+\varphi(t')-\varphi(t)\varphi(t')\). Call a pair open if it carries at least one edge.

\emph{An identity in an interval.} Consider the graph induced on \(I=[1,N]\), and let \(\cl^I_x\) be the cluster of \(x\) in it. For a cluster \(\cl\) of \(I\) let \(\tau(\cl)\) be the number of pairs \(e=\{x,x+d\}\subset I\) that meet \(\cl\), and let \(\sigma(\cl)\) be the sum of \(\ind\{e\text{ is open}\}-p\) over these pairs. Then
\begin{equation}\label{eq:identity}
 p\sum_{x=1}^{N-d}\E\bigl[\varphi(|\cl^I_x|)\,\varphi(|\cl^I_{x+d}|);\ \cl^I_x\ne\cl^I_{x+d}\bigr]=-\E\sum_{\cl}\sigma(\cl)\,\varphi(|\cl|),
\end{equation}
where the sum on the right is over the clusters of \(I\). To see this, fix the state of all pairs except \(e=\{x,x+d\}\), and look at the contribution of \(e\) to the right side. If the ends of \(e\) are connected without \(e\), then \(\ind\{e\text{ is open}\}-p\) is multiplied by a factor that does not depend on \(e\), and the mean is \(0\). Otherwise let \(t,t'\) be the sizes of the two clusters without \(e\). The mean over \(e\) of its contribution to the last sum is
\[
 p(1-p)\bigl[\varphi(t+t')-\varphi(t)-\varphi(t')\bigr]=-p(1-p)\varphi(t)\varphi(t'),
\]
and \(1-p\) is the probability that \(e\) is closed, so that \(\cl^I_x\ne\cl^I_{x+d}\).

\emph{An exponential moment.} Fix \(x\in I\), and let \(\cl=\cl^I_x\), \(\tau=\tau(\cl)\), \(\sigma=\sigma(\cl)\). Explore \(\cl\) by revealing one after the other the pairs that meet the part found so far. In this way all pairs that meet \(\cl\) are revealed, and each is independent of the past. For \(|\nu|\le1\)
\[
 \E\exp\bigl(\nu(\ind\{e\text{ is open}\}-p)\bigr)\le\exp\bigl(p(e^\nu-1-\nu)\bigr)\le\exp(p\nu^2),
\]
so \(\E\exp(\pm\nu\sigma-p\nu^2\tau)\le1\) for \(0<\nu\le1\).

\emph{The bound.} Since \(y\le e^y\), we have \(\nu|\sigma|\le p\nu^2\tau+e^{\nu\sigma-p\nu^2\tau}+e^{-\nu\sigma-p\nu^2\tau}\). Let \(w=\varphi(|\cl|)/|\cl|\). Then \(w\le h\), and \(w\tau\le2\varphi(|\cl|)\le2\), since each point lies in at most two pairs at distance \(d\). With \(\nu=\sqrt{h/p}\le1\) this gives
\[
 \E\,|\sigma|w\le2p\nu+\frac{2h}\nu=4\sqrt{ph}.
\]
The right side of \eqref{eq:identity} is the sum over \(x\in I\) of \(-\E[\sigma(\cl^I_x)\varphi(|\cl^I_x|)/|\cl^I_x|]\), so it is at most \(4N\sqrt{ph}\). If a cluster has at least \(M\) points, then \(\varphi\ge1-1/e\) for its size. Since \(4(1-1/e)^{-2}<11\), we get
\begin{equation}\label{eq:interval}
 \sum_{x=1}^{N-d}\Pp\bigl(\cl^I_x\ne\cl^I_{x+d},\ |\cl^I_x|\ge M,\ |\cl^I_{x+d}|\ge M\bigr)\le11N(pM)^{-1/2}.
\end{equation}

\emph{From \(I\) to \(\Z\).} For \(R\ge1\) let \(A_R\) be the event that \(0\) and \(d\) are not connected in \(G_K\), and that their clusters in the graph induced on \([-R,d+R]\) have at least \(M\) points each. If \(R<x\le N-d-R\), then the translate of \(A_R\) by \(x\) is contained in the event in \eqref{eq:interval}. So \((N-d-2R)\Pp(A_R)\le11N(pM)^{-1/2}\). Let first \(N\to\infty\) and then \(R\to\infty\). The events \(A_R\) increase to the event in the lemma.
\end{proof}

\subsection{Isoperimetry on the cube}

Two points of \(\{0,1\}^m\) are neighbours if they differ in one digit. For \(S\subset\{0,1\}^m\) and \(x\in S\) let \(h_S(x)\) be the number of neighbours of \(x\) outside \(S\).

\begin{lemma}\label{lem:harper}
Every \(S\subset\{0,1\}^m\), \(m\ge1\), satisfies
\begin{equation}\label{eq:tal}
 \sum_{x\in S}\sqrt{h_S(x)}\ \ge\ \sqrt3\,|S|\,\bigl(1-2^{-m}|S|\bigr).
\end{equation}
Consequently, if \(|S|\le2^m/2\), then at least \(\frac{\sqrt3}2|S|/\sqrt m\) points outside \(S\) have a neighbour in \(S\). For every \(S\) at least \(\frac{\sqrt3}2\min(|S|,2^m-|S|)\) edges of the cube join \(S\) to its complement.
\end{lemma}

Inequality \eqref{eq:tal} is known. With \(\sqrt2\) in place of \(\sqrt3\) it is due to Talagrand \cite{Ta}; see \cite[Theorem~1.2]{KP}. The constant \(\sqrt3\) follows from a result of Bobkov and Götze \cite{BG}, as noted in \cite[Section~1.1]{BIM}, where a better constant is proved. Up to constants the two consequences also follow from Harper's theorems on edges \cite{Ha64} and on neighbours \cite{Ha66}. We include a short proof by induction on the dimension, in the manner of \cite{Bo}.

\begin{proof}
Let \(\psi(t)=\sqrt3\,t(1-t)\). For \(f:\{0,1\}^m\to[0,1]\) let \(|\nabla f|^2(x)=\sum_i\bigl(\max(f(x)-f(x+e_i),0)\bigr)^2\), where \(x+e_i\) is \(x\) with digit \(i\) changed, and let \(\E\) be the mean over the cube. We show that
\begin{equation}\label{eq:bob}
 \E\sqrt{\psi(f)^2+|\nabla f|^2}\ \ge\ \psi(\E f).
\end{equation}
For the indicator function \(f\) of \(S\) this is \eqref{eq:tal}, since \(\psi(0)=\psi(1)=0\).

\emph{Two points.} Let \(0\le a\le b\le1\) and \(t=(b-a)/2\). We claim that
\begin{equation}\label{eq:two}
 \tfrac12\Bigl(\sqrt{\psi(b)^2+(b-a)^2}+\psi(a)\Bigr)\ge\psi\Bigl(\frac{a+b}2\Bigr).
\end{equation}
The right side equals \(\frac12(\psi(a)+\psi(b))+\sqrt3\,t^2\). So the claim is \(\sqrt{\psi(b)^2+4t^2}\ge\psi(b)+2\sqrt3\,t^2\), which after squaring becomes \(1\ge3\bigl(b(1-b)+t^2\bigr)\) if \(t>0\). This holds because \(t\le b/2\) and \(b-\frac34b^2\le\frac13\).

\emph{Induction.} For \(m=0\) both sides of \eqref{eq:bob} are equal. For the step let \(f_0,f_1\) be the restrictions of \(f\) to the two halves of the cube given by the last digit. Put \(a_j=\E f_j\), \(g_j=\sqrt{\psi(f_j)^2+|\nabla f_j|^2}\) and \(e_j'=\max(f_j-f_{1-j},0)\). By the convexity of the Euclidean norm on \(\mathbb R^2\) and the induction hypothesis
\[
 \E\sqrt{\psi(f)^2+|\nabla f|^2}=\frac12\sum_{j=0,1}\E\sqrt{g_j^2+e_j'^2}\ge\frac12\sum_{j=0,1}\sqrt{\psi(a_j)^2+\max(a_j-a_{1-j},0)^2},
\]
and by \eqref{eq:two} this is at least \(\psi(\frac{a_0+a_1}2)=\psi(\E f)\).

\emph{Consequences.} Apply \eqref{eq:tal} to the complement of \(S\). As \(h\le m\), the number of points outside \(S\) with a neighbour in \(S\) is at least \(\sqrt{3/m}\,|S|(1-2^{-m}|S|)\). For the edges use \(\sqrt h\le h\) in \eqref{eq:tal}.
\end{proof}

\section{Random sites on the cube, with a small set removed}\label{sec:cube}

\begin{lemma}\label{lem:cube}
Let \(0<p_0<1\). There are \(c,C>0\) that depend only on \(p_0\) with the following property. Let \(m\ge2\), and let \(F\) be a random subset of \(\{0,1\}^m\) that contains each point independently with probability \(p\ge p_0\). With probability at least \(1-Ce^{-cm}\) the following holds for every \(B\subset\{0,1\}^m\) with \(|B|\le2^mm^{-4}\): some component of \(F\setminus B\) contains all but \(C2^m/m\) points of \(F\).
\end{lemma}

The set \(B\) may depend on \(F\).

\begin{proof}
Write \(x+e_i\) for \(x\) with digit \(i\) changed. In this proof \(c,C\) depend on \(p_0\) only and may change from line to line. Consider
\begin{enumerate}[label=(P\arabic*)]
\item the points \(x\) with fewer than \(pm/2\) neighbours in \(F\);
\item the triples \((y,i,j)\), \(i\ne j\), for which fewer than \(p^3m/2\) indices \(l\notin\{i,j\}\) have \(y+e_l\), \(y+e_l+e_i\) and \(y+e_l+e_i+e_j\) all in \(F\);
\item the pairs \((x,i)\) for which fewer than \(p^2m/2\) indices \(j\ne i\) have \(x+e_j\) and \(x+e_i+e_j\) both in \(F\).
\end{enumerate}
For given \(x\), or \((y,i,j)\), or \((x,i)\), the sets of points that belong to different indices are disjoint. So by Chernoff's bound each of these has probability at most \(e^{-3cm}\), if \(m\) is large. Hence with probability at least \(1-Ce^{-cm}\) each of the three lists has at most \(2^me^{-cm}\) elements, and \(|F|\ge p2^m/2\). Assume this, and let \(|B|\le2^mm^{-4}\).

Let \(F\setminus B=S\cup S'\) be a partition without edges between \(S\) and \(S'\). We show that \(\min(|S|,|S'|)\le C2^m/m\).

(1) \emph{Triples \((y,i,j)\) with \(y\in S\) and \(y'=y+e_i+e_j\in S'\).} For every \(l\) the path \(y\), \(y+e_l\), \(y+e_l+e_i\), \(y+e_l+e_i+e_j\), \(y'\) must leave \(F\setminus B\). So \((y,i,j)\) is in the list (P2), or at least \(p^3m/2\) indices \(l\) have one of the three middle points in \(B\). At most \(3|B|m^3\) quadruples \((y,i,j,l)\) have this last property. So there are at most \(2^me^{-cm}+6|B|m^2/p^3\le C2^mm^{-2}\) such triples.

(2) \emph{Types.} A point \(x\) has type \(S\) if it has a neighbour in \(S\) and none in \(S'\), and type \(S'\) in the opposite case. Otherwise it is atypical. If \(x\) has neighbours \(x+e_i\in S\) and \(x+e_j\in S'\), then \((x+e_i,i,j)\) is a triple as in (1). If \(x\) has no neighbour in \(F\setminus B\), then it is in the list (P1), or it has at least \(pm/2\) neighbours in \(B\), which holds for at most \(2|B|/p\) points. So there are at most \(C2^mm^{-2}\) atypical points.

(3) \emph{Neighbours of different type.} If \(x\) has type \(S\) and \(x+e_i\) has type \(S'\), then for no \(j\ne i\) are \(x+e_j\) and \(x+e_i+e_j\) both in \(F\setminus B\), since these two are neighbours and would lie on the same side. So \((x,i)\) is in the list (P3), or at least \(p^2m/2\) indices \(j\) have one of the two points in \(B\), which holds for at most \(4|B|m/p^2\) pairs. So there are at most \(C2^mm^{-3}\) such pairs.

(4) Let \(Y\) be the set of points of type \(S\). By (2) and (3) it is joined to its complement by at most \(C2^mm^{-3}+m\,C2^mm^{-2}\le C2^m/m\) edges. By the last statement of Lemma~\ref{lem:harper}, \(Y\) or its complement has at most \(C2^m/m\) points. In the first case
\[
 m|S|=\sum_x\#\{\text{neighbours of \(x\) in \(S\)}\}\le m\bigl(|Y|+\#\{\text{atypical points}\}\bigr),
\]
so \(|S|\le C2^m/m\). In the second case \(|S'|\le C2^m/m\) in the same way.

Let \(C_2\) be the constant just found. If \(F\setminus B\) has a component with more than \(C_22^m/m\) points, take it as \(S\), and the rest has at most \(C_22^m/m\) points. If all components are smaller, add components until their union has more than \(C_22^m/m\) points. It has at most \(2C_22^m/m\), so for large \(m\) the rest has more than \(C_22^m/m\) points as well, a contradiction. So one component contains all but \(C_22^m/m\) points of \(F\setminus B\), and all but \((C_2+1)2^m/m\) points of \(F\). Small \(m\) are covered by the choice of \(C\).
\end{proof}

\section{A criterion for percolation below \texorpdfstring{\(\lambda\)}{lambda}}\label{sec:criterion}

\subsection{Statement}

Fix \(\lambda\) with \(\theta=\theta(\lambda)>0\), and put \(K=\lambda J\). Fix a power of two \(Q\) such that \(J_d>0\) for every power of two \(d\ge Q\).

Let \(N=2^s\), let \(L\le N\) be a power of two and let \(0<n_1\le M_1\). For \(x\in\Z\) let \(\chi(x)=1\) if the cluster of \(x\) in the graph induced on \([x-L/4,x+L/4]\) has at least \(n_1\) points, and \(\chi(x)=0\) otherwise. If \(\chi(x)=1\) then \(|\cl_x|\ge n_1\). Call \(x\) \emph{defective} if \(\chi(x)=1\) and \(|\cl_x|<M_1\). For a power of two \(d<N\) let \(\beta(d)\) be \(1/N\) times the mean number of \(x\) with \(1\le x<x+d\le N\) such that
\begin{equation}\label{eq:beta}
 \chi(x)=\chi(x+d)=1,\quad x\text{ and }x+d\text{ are not defective},\quad x\text{ is not connected to }x+d\text{ in }[1,N].
\end{equation}
All this refers to \(\Pp_K\).

\begin{proposition}\label{prop:criterion}
There is \(b_0\), depending only on \(\theta\), with the following property. Let \(b\ge b_0\) be an integer and \(C_0<\infty\). Suppose that for arbitrarily large integers \(k\) there are an integer \(s\in(k/2,k]\), powers of two \(L<D_0<D\le N/4\), where \(N=2^s\), and numbers \(0<n_1\le M_1\) such that
\begin{enumerate}[label=(\roman*)]
\item \(k^b/2\le D_0/L\le k^b\), \(k^b/2\le D/D_0\le k^b\) and \(L\ge kQ\);
\item \(\Pp(\chi(0)=1)\ge\theta-1/k\) and \(\Pp(0\text{ is defective})\le C_0(\log k)/k\);
\item \(\beta(d)\le C_0(\log k)^{-2}\) for the powers of two \(D_0\le d<D\), and \(\beta(d)\le k^{-4}\) for the powers of two \(Q\le d<D_0\);
\item \(2^jJ_{2^j}D/N\ge(\log j)^5/C_0\) for all integers \(j\ge s\).
\end{enumerate}
Then \(\theta(\lambda')>0\) for some \(\lambda'<\lambda\).
\end{proposition}

The proof takes the rest of this section. Put \(\delta=2^{-14}\theta^2\) and use Lemma~\ref{lem:cube} with \(p_0=\theta/2\). This fixes \(b_0\), as will be said in Section~\ref{sec:short}. Below, \(C\) and \(c'\) are positive constants that may depend on \(\lambda,J,Q,\theta,b\) and \(C_0\), but not on \(k\), and may change from line to line. We take \(k\) as in the proposition and as large as needed, and write \(I=[1,N]\) and \(\vartheta=\Pp(\chi(0)=1)\). For \(k\ge2/\theta\) we have \(\vartheta\ge\theta/2\), so
\begin{equation}\label{eq:delta}
 32\,\delta\le\vartheta^2\qquad\text{and}\qquad 8\,\delta\le\vartheta^2/512 .
\end{equation}
Let \(F=\{x\in Q\Z:\chi(x)=1\}\). The variables \(\chi(x)\) are increasing functions of the edges, and \(\chi(x)\), \(\chi(y)\) are independent if \(|x-y|>L/2\).

\subsection{Blocks of length \texorpdfstring{\(D_0\)}{D0}}\label{sec:short}

Cut \(I\) into intervals \(V'\) of length \(D_0\). Let \(w\) be the smallest multiple of \(Q\) in \(V'\), and write the points of \(V'\cap Q\Z\) as
\[
 x=w+Qu+Lz,\qquad 0\le u<2^\ell=L/Q,\quad 0\le z<2^m=D_0/L .
\]
We read \(u\) and \(z\) in binary, as points of cubes of dimensions \(\ell\) and \(m\). Here \(1\le\ell\le k\), and \(b\log_2k-1\le m\le b\log_2k\). A change of one digit of \(u\) or \(z\) changes \(x\) by a power of two in \([Q,D_0)\).

For given \(u\) let \(F_u\) be the set of \(z\) with \(\chi(w+Qu+Lz)=1\). These variables are independent for different \(z\). Let \(B_u\) be the set of \(z\in F_u\) for which the point is defective, or for which there is \(z'\in F_u\), different from \(z\) in one digit, such that neither point is defective and the two are not connected in \(I\). So if \(z,z'\in F_u\setminus B_u\) differ in one digit, their points belong to the same cluster of \(I\). By (ii) and (iii) the mean of \(|B_u|/2^m\), averaged over \(u\) and over the blocks \(V'\), is at most
\[
 C_0\frac{\log k}k+2Qm\,k^{-4}\le C\,\frac{\log k}k .
\]

Call \(u\) \emph{good} if \(|B_u|\le2^mm^{-4}\), \(F_u\) has the property in Lemma~\ref{lem:cube}, and \(|F_u|\ge\vartheta2^m/2\). The last two conditions fail with probability at most \(Ce^{-cm}\), where \(c\) depends only on \(\theta\). We choose \(b_0\ge2\) so large that this is at most \(1/k\) for \(b\ge b_0\) and large \(k\). So the mean proportion of the \(u\) that are not good, averaged over the \(V'\), is at most \(Cm^4(\log k)/k+1/k\le(\log k)^6/k\).

For good \(u\) let \(T_u\) be the cluster of \(I\) that contains the points of all but \(C2^m/m\) elements of \(F_u\). It contains the point of some \(z\in F_u\setminus B_u\), whose cluster in \(G_K\) has at least \(M_1\) points. So
\begin{equation}\label{eq:nodefect}
 \text{no point }x\in T_u\text{ with }\chi(x)=1\text{ is defective.}
\end{equation}

Let \(u,u'\) be good and different in digit \(i\) only, and suppose that \(T_u\ne T_{u'}\). By Harris' inequality \(\chi(w+Qu+Lz)\chi(w+Qu'+Lz)\) has mean at least \(\vartheta^2\), and for even \(z\) these variables are independent. So, outside an event of probability at most \(e^{-c'2^m}\), at least \(\vartheta^22^m/4\) values of \(z\) have both factors equal to \(1\). For all but \(C2^m/m\) of these, the two points lie in \(T_u\) and in \(T_{u'}\). Then they are not connected in \(I\), and by \eqref{eq:nodefect} they are not defective. So the pair \((u,i)\) gives at least \(\vartheta^22^m/8\) pairs that are counted in \(\beta(Q2^i)\). Hence the mean number of such \((u,i)\), divided by \(2^\ell\) and averaged over the \(V'\), is at most
\[
 C\sum_{i<\ell}\beta(Q2^i)+\ell e^{-c'2^m}\le Ck\cdot k^{-4}+ke^{-c'2^m}\le k^{-2}.
\]

Suppose that no cluster of \(I\) is \(T_u\) for at least \((1-3\delta)2^\ell\) values of \(u\). Then more than \(\delta2^\ell\) of the \(u\) are not good, or the good \(u\) can be divided into two sets \(S,S'\) with at least \(\delta2^\ell\) elements each, such that \(T_u\ne T_{u'}\) for \(u\in S\) and \(u'\in S'\). (If some cluster is \(T_u\) for at least \(\delta2^\ell\) good \(u\), let \(S\) be the set of these. Otherwise collect such classes until they have at least \(\delta2^\ell\) elements; they then have at most \(2\delta2^\ell\).) The first case has probability at most \((\log k)^6/(\delta k)\), on average over \(V'\). In the second case one of the sets, say \(S\), has at most \(2^\ell/2\) elements, and by Lemma~\ref{lem:harper} at least \(c_\delta2^\ell/\sqrt\ell\) neighbours outside, where \(c_\delta=\frac{\sqrt3}2\delta\). Each of these is not good, or lies in \(S'\) and gives a pair \((u,i)\) as above. So the proportion of the \(u\) that are not good plus the number of such pairs divided by \(2^\ell\) is at least \(c_\delta k^{-1/2}\). By Markov's inequality this has probability at most \(Ck^{1/2}\bigl((\log k)^6/k+k^{-2}\bigr)\), on average over \(V'\).

So, on average over \(V'\), with probability at least \(1-k^{-1/3}\) there is a cluster \(T(V')\) of \(I\) that is \(T_u\) for at least \((1-3\delta)2^\ell\) values of \(u\). It is unique, as \(3\delta<\frac12\). We call \(V'\) \emph{good} if it exists. Then
\begin{equation}\label{eq:short}
 |(F\cap V')\setminus T(V')|\le3\delta2^{\ell+m}+C2^{\ell+m}/m\le4\delta D_0/Q .
\end{equation}

\subsection{Blocks of length \texorpdfstring{\(D\)}{D}}\label{sec:long}

Let \(V\) be an interval of length \(D\) in the partition of \(I\) into such intervals. It consists of \(2^{m'}=D/D_0\) blocks of length \(D_0\). We number them by \(v\), read in binary, and write \(T(v)\) for \(T(V')\) if \(V'\) is the block with number \(v\) and is good. Here \(m'\le b\log_2k\).

Let \(v,v'\) be good and different in digit \(i\) only, let \(T(v)\ne T(v')\), and let \(d=D_02^i\). The points \(x\) of the first block with \(x\in Q\Z\) and \(\chi(x)=\chi(x+d)=1\) have mean number at least \(\vartheta^2D_0/Q\). Each of the variables \(\chi(x)\chi(x+d)\) is independent of all but at most \(CL\) of the others, so by Chebyshev's inequality there are at least \(\vartheta^2D_0/(2Q)\) such points, outside an event of probability at most \(CL/D_0\le C/k\). By \eqref{eq:short} and \eqref{eq:delta} at least
\[
 \frac{\vartheta^2D_0}{2Q}-\frac{8\delta D_0}Q\ge\frac{\vartheta^2D_0}{4Q}
\]
of them have \(x\in T(v)\) and \(x+d\in T(v')\). Then \(x\) and \(x+d\) are not connected in \(I\). Since \(T(v)\) and \(T(v')\) are of the form \(T_u\) with good \(u\), \eqref{eq:nodefect} shows that they are not defective. So these pairs are counted in \(\beta(d)\). Hence the mean number of such \((v,i)\), divided by \(2^{m'}\) and averaged over the \(V\), is at most
\[
 C\sum_{i<m'}\bigl(\beta(D_02^i)+1/k\bigr)\le Cm'\bigl((\log k)^{-2}+1/k\bigr)\le C/\log k .
\]
The mean proportion of the \(v\) that are not good is at most \(k^{-1/3}\).

Now use Lemma~\ref{lem:harper} for the cube of the \(v\) as before, with \(m'\) in place of \(\ell\). On average over the \(V\), with probability at least
\[
 1-C\sqrt{m'}\,\bigl(k^{-1/3}+1/\log k\bigr)\ge1-C(\log k)^{-1/2},
\]
there is a cluster \(T\) of \(I\) that is \(T(v)\) for at least \((1-3\delta)2^{m'}\) of the \(v\), and then
\begin{equation}\label{eq:long}
 |(F\cap V)\setminus T|\le3\delta\frac DQ+4\delta\frac DQ\le8\delta\frac DQ .
\end{equation}
There are \(N/D\ge4\) intervals \(V\) in \(I\), so the average over all of them except the first and the last satisfies the same bound with \(2C\) in place of \(C\). Hence there is a constant \(C_1\) and one interval \(V_*\) among these, which is not random, such that with probability at least \(1-C_1(\log k)^{-1/2}\) some cluster \(T\) of \(I\) satisfies \eqref{eq:long} with \(V=V_*\). The windows \([x-L/4,x+L/4]\) with \(x\in V_*\) lie in \(I\). So this event, and also the set \(F\cap V_*\), depend only on the edges inside \(I\).

\subsection{Renormalization below \texorpdfstring{\(\lambda\)}{lambda}}\label{sec:renorm}

The last step is a statement of its own, which does not refer to \(\lambda\). We use the notation \(Q\), \(L\), \(n_1\), \(\chi\) and \(F\) as above, but for \(\Pp_{\lambda'}\).

\begin{lemma}\label{lem:renorm}
Let \(0<\lambda_0<\infty\), \(0<\theta_0\le1\) and \(C_0<\infty\). There is \(k_0\), depending only on these numbers and on \(Q\), with the following property. Let \(\lambda'\ge\lambda_0\), \(k\ge k_0\) and \(s\in(k/2,k]\) be such that, with \(N=2^s\) and \(I=[1,N]\), there are powers of two \(Q\le L\le D\le N\), a number \(n_1>0\) and an interval \(V_*\subset I\) of length \(D\) with
\begin{enumerate}[label=(\alph*)]
\item \(D/L\ge k^2/4\), and \([x-L/4,x+L/4]\subset I\) for all \(x\in V_*\);
\item \(2^jJ_{2^j}D/N\ge(\log j)^5/C_0\) for all integers \(j\ge s\);
\item \(\vartheta_1:=\Pp_{\lambda'}(\chi(0)=1)\ge\theta_0\);
\item with \(\Pp_{\lambda'}\)-probability at least \(1-(\log k)^{-1/3}\) some cluster \(T\) of \(I\) satisfies \(|(F\cap V_*)\setminus T|\le\vartheta_1^2D/(256\,Q)\).
\end{enumerate}
Then \(\theta(\lambda')>0\).
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:criterion}, given Lemma~\ref{lem:renorm}]
Let \(V_*\) be the interval found in Section~\ref{sec:long}. The event there depends on finitely many pairs, and so does \(\chi(0)\). So there is \(\lambda'\in(\lambda/2,\lambda)\) such that under \(\Pp_{\lambda'}\) it has probability at least \(1-2C_1(\log k)^{-1/2}\ge1-(\log k)^{-1/3}\), and \(\vartheta_1\ge\vartheta/\sqrt2\ge\theta/3\). By \eqref{eq:delta}, \(8\delta\le\vartheta^2/512\le\vartheta_1^2/256\), so \eqref{eq:long} gives (d). Condition (a) holds by (i), and (b) is (iv). So we can apply Lemma~\ref{lem:renorm} with \(\lambda_0=\lambda/2\) and \(\theta_0=\theta/3\). Its \(k_0\) does not depend on \(k\) or \(\lambda'\).
\end{proof}

Before we prove the lemma, we note a second consequence.

\begin{corollary}\label{cor:finite}
Suppose that \(2^jJ_{2^j}\ge c_1(\log j)^5\) for some \(c_1>0\) and all large \(j\). Then \(\lambda_c<\infty\).
\end{corollary}

\begin{proof}
Let \(Q\) be a power of two with \(J_d>0\) for all powers of two \(d\ge Q\). Use Lemma~\ref{lem:renorm} with \(\lambda_0=\theta_0=1\) and \(C_0=4/c_1\). Let \(n_1=1\), so that \(\chi(x)=1\) for all \(x\). Fix a large \(k\ge k_0\), and let \(s=k\), \(D=N/4\), let \(V_*\) be the second quarter of \(I\), and let \(L\) be a power of two with \(Q\le L\le4D/k^2\). Then (a), (b) and (c) hold. As \(\lambda'\to\infty\), the probability that all pairs \(\{x,x+Q\}\) in \(I\) are open tends to \(1\). Then all points of \(I\cap Q\Z\) lie in one cluster of \(I\), which gives (d) with \(0\) on the right side. So \(\theta(\lambda')>0\) for large \(\lambda'\).
\end{proof}

The assumptions of both theorems imply that of Corollary~\ref{cor:finite}.

\begin{proof}[Proof of Lemma~\ref{lem:renorm}]
Everything refers to \(\Pp_{\lambda'}\). The constants \(c'\) and \(C\) and the lower bounds for \(k\) depend only on \(\lambda_0\), \(\theta_0\), \(C_0\) and \(Q\).

\paragraph{Blocks of level \(j\).} Let \(s_0=s\) and \(\delta_2=\vartheta_1^2/16\). Let
\[
 \rho_0=(\log k)^{-1/3},\qquad\rho_{j+1}=\rho_j^{5/4}.
\]
Given \(s_j\), let \(2^{r_j}\) be the largest power of two that is at most \(\min\bigl(\rho_j^{-1/4},(\log s_j)^2\bigr)\), and let \(s_{j+1}=s_j+r_j\). For large \(k\) we have \(2^{r_j}\ge\max(4,2/\delta_2)\) for all \(j\). Let \(N_j=2^{s_j}\) and \(D_j'=DN_j/N\). A \emph{block of level \(j\)} is an interval \((aN_j,(a+1)N_j]\) with \(a\in\Z\). It consists of \(N_j/N\) translates of \(I\) by multiples of \(N\). Let \(X_j\) be the union over these translates of the translates of \(V_*\cap Q\Z\), so \(|X_j|=D_j'/Q\). Let \(F_j\) be the set of points of \(X_j\) with \(\chi=1\). It depends only on edges inside the translates of \(I\). Let \(T_j\) be a cluster of the block that contains the largest number of points of \(F_j\), with a fixed rule for ties, and let
\[
 \Lambda_j=|F_j\setminus T_j|\,Q/D_j'\in[0,1]
\]
be its \emph{loss}. Call the block good if \(\Lambda_j\le\delta_2\). Let \(\pi_j\) be the probability that it is not good and \(\zeta_j=\E\Lambda_j\). By (d)
\begin{equation}\label{eq:start}
 \pi_0\le\rho_0,\qquad\zeta_0\le\delta_2/16+\rho_0\le\delta_2/8 .
\end{equation}

\paragraph{From level \(j\) to level \(j+1\).} Write \(r=r_j\). A block of level \(j+1\) consists of \(2^r\) blocks of level \(j\), which we number in binary. Let two of them, with numbers \(v,v'\) that differ in digit \(i\) only, be good, and let \(d=N_j2^i\). Let \(X_j(v)\), \(T_j(v)\) and \(\Lambda_j(v)\) refer to the block with number \(v\).

For \(x\in X_j(v)\) the variables \(\chi(x)\) and \(\chi(x+d)\) are independent, so both are \(1\) with probability \(\vartheta_1^2\). Divide the translates of \(V_*\) in the block \(v\) into intervals of length \(L\). The numbers of \(x\in X_j(v)\) with \(\chi(x)=\chi(x+d)=1\) in every second of these intervals are independent, and at most \(L/Q\). So by Hoeffding's inequality there are at least \(\vartheta_1^2D_j'/(2Q)\) such \(x\) in all, outside an event of probability at most \(2\exp(-c'D_j'/L)\). By (a), \(D_j'/L\ge k^22^{s_j-s_0}/4\ge s_j\), since \(s_0\le k\). As both blocks are good, at least
\[
 \Bigl(\frac{\vartheta_1^2}2-2\delta_2\Bigr)\frac{D_j'}Q\ \ge\ \frac{\vartheta_1^2D_j'}{4Q}
\]
of these \(x\) have \(x\in T_j(v)\) and \(x+d\in T_j(v')\). The edges between the two blocks are independent of the edges inside them. So, given the latter, \(T_j(v)\) and \(T_j(v')\) are not joined by an edge of length \(d\) with probability at most \(\exp(-\lambda'J_d\vartheta_1^2D_j'/(4Q))\). By (b), applied to \(s_j+i\ge s\),
\[
 J_dD_j'=2^{-i}\,2^{s_j+i}J_{2^{s_j+i}}\,\frac DN\ \ge\ 2^{-r}\,\frac{(\log s_j)^5}{C_0}\ \ge\ \frac{(\log s_j)^3}{C_0}.
\]
Let \(\eta_j\) be the probability that for some good \(v,v'\) that differ in one digit there are too few \(x\) as above, or \(T_j(v)\) and \(T_j(v')\) are not joined. Then
\begin{equation}\label{eq:join}
 \eta_j\le r2^r\bigl(2e^{-c's_j}+e^{-c'(\log s_j)^3}\bigr)\le\tfrac12s_j^{-4}
\end{equation}
for large \(k\), since \(r2^r\le(\log s_j)^3\).

If at most one of the \(2^r\) blocks is not good, then the good ones form a connected subset of the cube, because \(r\ge2\) and the cube stays connected after the removal of one point. If moreover the event in the definition of \(\eta_j\) does not occur, then the \(T_j(v)\) with good \(v\) lie in one cluster of the block of level \(j+1\). So \(\Lambda_{j+1}\) is at most the average of the \(2^r\) losses \(\Lambda_j(v)\), plus \(2^{-r}\) if one block is not good. The losses \(\Lambda_j(v)\) are independent. Two or more blocks are not good with probability at most \(4^r\pi_j^2\). Therefore
\begin{align}
 \zeta_{j+1}&\le\zeta_j+\pi_j+4^{r_j}\pi_j^2+\eta_j,\label{eq:zeta}\\
 \pi_{j+1}&\le\Pp\Bigl(2^{-r_j}\sum_v\Lambda_j(v)>\frac{\delta_2}2\Bigr)+4^{r_j}\pi_j^2+\eta_j,\label{eq:pi}
\end{align}
where we used \(2^{-r_j}\le\delta_2/2\). If \(\zeta_j\le\delta_2/4\), then by Chernoff's bound for independent variables in \([0,1]\) the first term on the right side of \eqref{eq:pi} is at most \(\exp(-\delta_22^{r_j}/12)\).

\paragraph{Induction.} We claim that, for large \(k\),
\begin{equation}\label{eq:claim}
 \pi_j\le\max(\rho_j,s_j^{-3})\qquad\text{and}\qquad\zeta_j\le\delta_2/4\qquad\text{for all }j\ge0 .
\end{equation}
For \(j=0\) this is \eqref{eq:start}. Suppose that it holds up to \(j\). Since \(2^{r_j}\) is at least half of the minimum in its definition,
\[
 \exp\bigl(-\delta_22^{r_j}/12\bigr)\le\exp\bigl(-c'\rho_j^{-1/4}\bigr)+\exp\bigl(-c'(\log s_j)^2\bigr)\le\tfrac14\rho_j^{5/4}+\tfrac12s_j^{-4}.
\]
If \(\pi_j\le\rho_j\), then \(4^{r_j}\pi_j^2\le\rho_j^{-1/2}\rho_j^2\le\frac14\rho_j^{5/4}\). Otherwise \(\pi_j\le s_j^{-3}\) and \(4^{r_j}\pi_j^2\le(\log s_j)^4s_j^{-6}\le\frac12s_j^{-4}\). With \eqref{eq:join} and \eqref{eq:pi} this gives
\[
 \pi_{j+1}\le\tfrac12\rho_{j+1}+2s_j^{-4}\le\max(\rho_{j+1},s_{j+1}^{-3}),
\]
because \(s_{j+1}\le2s_j\), so that \(2s_j^{-4}\le\frac1{16}s_j^{-3}\le\frac12s_{j+1}^{-3}\) for \(s_j\ge32\). By \eqref{eq:zeta},
\[
 \zeta_{j+1}\le\zeta_0+\sum_{i\le j}\bigl(\pi_i+4^{r_i}\pi_i^2+\eta_i\bigr)\le\frac{\delta_2}8+C\sum_{i\ge0}\bigl(\rho_i+s_i^{-3}\bigr).
\]
The last sum tends to \(0\) as \(k\to\infty\), since \(\rho_{i+1}/\rho_i\le\rho_0^{1/4}\) and \(s_i\ge s_0+i\). So \(\zeta_{j+1}\le\delta_2/4\) if \(k\) is large, and this lower bound for \(k\) does not depend on \(j\). This proves \eqref{eq:claim}.

\paragraph{Conclusion.} Let \(j\ge0\). The mean of \(|F_j|\) is \(\vartheta_1D_j'/Q\), and by Chebyshev's inequality \(|F_j|\ge\vartheta_1D_j'/(2Q)\) with probability at least \(\frac12\) if \(k\) is large. By \eqref{eq:claim} \(\Lambda_j\le\delta_2\le\vartheta_1/4\) with probability at least \(\frac34\). So with probability at least \(\frac14\) a block of length \(N_j\) contains a cluster with at least
\[
 \frac{\vartheta_1D_j'}{4Q}=\kappa N_j\quad\text{points, where}\quad\kappa=\frac{\vartheta_1D}{4QN}
\]
does not depend on \(j\). Hence the mean number of \(x\in[1,N_j]\) with \(|\cl_x|\ge\kappa N_j\) is at least \(\kappa N_j/4\), and \(\Pp_{\lambda'}(|\cl_0|\ge\kappa N_j)\ge\kappa/4\) for every \(j\). It follows that \(\theta(\lambda')\ge\kappa/4>0\).
\end{proof}

\section{The estimate at one distance}\label{sec:distance}

We keep the notation of the last section: \(K=\lambda J\), \(\theta(\lambda)>0\), \(N=2^s\), and \(\chi\), \emph{defective} and \(\beta(d)\) are defined with \(L\), \(n_1\) and \(M_1\).

\begin{lemma}\label{lem:one}
Let \(d\in[Q,N)\) be a power of two, \(0<U\le K_d/2\), \(0<M\le M_1\), and let \(0\le n\le N\) be an integer. Then
\begin{equation}\label{eq:one}
 \beta(d)\le4MU+11\Bigl(\frac{2+K_d}{K_dM}\Bigr)^{1/2}+\frac nN+\frac{c_K(N)-c_K(n)}{NU}.
\end{equation}
\end{lemma}

\begin{proof}
Let \(H\) be the kernel \(K\) with \(K_d\) replaced by \(K_d-U\), and let \(K^u\) be \(K\) with \(K_d\) replaced by \(K_d-(1-u)U\). Put \(\Delta=p_K-p_H\) and \(f(n)=q_K(n)-q_H(n)=n\Delta-c_K(n)+c_H(n)\). By Lemma~\ref{lem:excess}, \(0\le\Delta\le U\), \(f(n)\ge0\), and \(c_H\) is nondecreasing. So
\[
 f(N)\ge f(N)-f(n)\ge(N-n)\Delta-\bigl[c_K(N)-c_K(n)\bigr],
\]
and by the two formulas in Lemma~\ref{lem:excess}
\begin{align*}
 \int_0^1U\sum_{x=1}^{N-d}\Pp_{K^u}\bigl(x\leftrightarrow x+d,\text{ but not in }I\bigr)\,\dd u
 &\le N\Delta-f(N)\\
 &\le nU+c_K(N)-c_K(n).
\end{align*}
Hence there is \(u\in[0,1]\) for which the sum over \(x\) is at most \(n+[c_K(N)-c_K(n)]/U\). Fix it, and write \(G_K\) as the union of \(G_{K^u}\) and an independent graph \(G'\), whose edges have length \(d\) and mean multiplicity \((1-u)U\).

Let \(x\) satisfy \eqref{eq:beta}. Then \(|\cl_x^K|\ge M_1\ge M\) and \(|\cl_{x+d}^K|\ge M\). If \(|\cl_x^{K^u}|<M\), then an edge of \(G'\) has an end in \(\cl_x^{K^u}\). This has probability at most \(2MU\), as \(G'\) is independent of \(G_{K^u}\). The same holds for \(x+d\). If both clusters in \(G_{K^u}\) have at least \(M\) points and are different, we use Lemma~\ref{lem:ghost} for \(K^u\). As \(K^u_d\ge K_d/2\), it applies with some \(p\ge1-\exp(-K_d/2)\ge K_d/(2+K_d)\), and this gives the second term. In the remaining case \(x\) and \(x+d\) are connected in \(G_{K^u}\). They are not connected in \(I\) in \(G_{K^u}\), since otherwise they would be connected in \(I\) in \(G_K\). The mean number of these \(x\) is at most \(n+[c_K(N)-c_K(n)]/U\). Add up and divide by \(N\).
\end{proof}

In the applications \(K_d\le\lambda\sum_iJ_i\), and the second term is at most \(C(K_dM)^{-1/2}\).

\begin{lemma}\label{lem:window}
\(\Pp(\chi(0)=1)\ge\theta-8\lambda n_1\Phi(L)/L\).
\end{lemma}

\begin{proof}
Explore the cluster of \(0\), one vertex after the other, until at least \(n_1\) vertices are found or the cluster is exhausted. On \(\{|\cl_0|\ge n_1\}\) the edges of at most \(n_1\) vertices are looked at. The sum of \(\min(\text{length},L/4)\) over the new edges at one vertex has mean at most \(2\lambda\sum_d\min(d,L/4)J_d\le2\lambda\Phi(L)\). So by Markov's inequality the total is at least \(L/4\) with probability at most \(8\lambda n_1\Phi(L)/L\). If it is less than \(L/4\), all vertices found are connected to \(0\) in \([-L/4,L/4]\), and \(\chi(0)=1\). Finally \(\Pp(|\cl_0|\ge n_1)\ge\theta\).
\end{proof}

\section{Proof of Theorem \ref{thm:power}}\label{sec:power}

Let \(\theta(\lambda)>0\), and let \(Q\ge2\) be a power of two such that \(u_j\ge\alpha j^a\) for all \(j\) with \(2^j\ge Q\). We take an integer
\[
 b\ge\max(b_0,\,4a+17)
\]
and verify the conditions of Proposition~\ref{prop:criterion} for the large \(k\) with \(\Phi(2^k)\le k^{1+a}/\alpha\). The constants \(C,c'\) are as in Section~\ref{sec:criterion}. Let \(B\) be the largest power of two that is at most \(k^b\), and \(E\) the largest power of two that is at most \(k^{3a/4}\). For \(s\in(k/2,k]\) and \(N=2^s\) put
\[
 D=N/E,\qquad D_0=D/B,\qquad L=D_0/B,\qquad n_1=Lk^{-b},\qquad M_1=D .
\]
Then (i) holds for large \(k\), and
\begin{equation}\label{eq:Klow}
 dK_d\ge c'k^a\ \text{ for }d=2^j,\ \tfrac k4\le j\le k,\qquad dK_d\ge c'\ \text{ for the powers of two }d\ge Q.
\end{equation}

\paragraph{The choice of \(s\).} Let \(t=\lceil b\log_2k\rceil\) and \(n=2^{-t}N\). By Lemma~\ref{lem:excess}, \(c_K\) is nondecreasing and \(c_K(2^k)\le\lambda\Phi(2^k)\). So
\[
 \sum_{k/2<s\le k}\bigl[c_K(2^s)-c_K(2^{s-t})\bigr]\le t\,c_K(2^k)\le Ck^{1+a}\log k .
\]
The numbers \(n_1\) and \(M_1\) are proportional to \(2^s\), and \(M_1/n_1\le Ck^{3b}\). So each cluster size lies in \([n_1,M_1)\) for at most \(C\log k\) values of \(s\), and the sum over \(s\) of \(\Pp(n_1\le|\cl_0|<M_1)\) is at most \(C\log k\). By Markov's inequality there is \(s\in(k/2,k]\) with
\begin{equation}\label{eq:good1}
 c_K(N)-c_K(n)\le Ck^a\log k,\qquad\Pp(n_1\le|\cl_0|<M_1)\le C(\log k)/k .
\end{equation}
Fix this \(s\).

\paragraph{Condition (ii).} The second part follows from \eqref{eq:good1}. By Lemma~\ref{lem:window}, \(\Pp(\chi(0)=1)\ge\theta-8\lambda k^{-b}\Phi(2^k)\ge\theta-Ck^{1+a-b}\ge\theta-1/k\).

\paragraph{Condition (iii).} Let \(D_0\le d<D\). Then \(dK_d\ge c'k^a\) by \eqref{eq:Klow}. Use Lemma~\ref{lem:one} with
\[
 M=dk^{-3a/4}\le M_1,\qquad U=\tfrac{c'}2k^{a/2}/d\le K_d/2 .
\]
The four terms in \eqref{eq:one} are at most \(Ck^{-a/4}\), \(Ck^{-a/8}\), \(k^{-b}\) and
\[
 \frac{Ck^a(\log k)\,d}{Nk^{a/2}}\le Ck^{a/2}(\log k)\frac DN\le Ck^{-a/4}\log k .
\]
So \(\beta(d)\le Ck^{-a/8}\log k\le(\log k)^{-2}\).

Let \(Q\le d<D_0\). Then \(K_d\ge c'/d\ge c'/D_0\). Take \(M=D_0k^{b/2}\le M_1\) and \(U=k^{-b/4}/M=k^{-3b/4}/D_0\le K_d/2\). The four terms are at most \(4k^{-b/4}\), \(Ck^{-b/4}\), \(k^{-b}\) and
\[
 \frac{Ck^a(\log k)k^{3b/4}D_0}N\le Ck^{a-b/4}\log k,
\]
as \(D_0\le D/B\le2Nk^{-b}\). So \(\beta(d)\le k^{-4}\), since \(b/4>a+4\).

\paragraph{Condition (iv).} Let \(j\ge s\). Then \(k\le2s\le2j\), so
\[
 2^jJ_{2^j}\,D/N\ge\alpha j^ak^{-3a/4}\ge c'j^{a/4}\ge c'(\log j)^5 .
\]
So all conditions hold with a suitable \(C_0\), and Theorem~\ref{thm:power} follows from Proposition~\ref{prop:criterion} and Corollary~\ref{cor:finite}.\qed

\section{Proof of Theorem \ref{thm:regular}}\label{sec:regular}

Let \(\theta(\lambda)>0\), and put
\[
 q=(A+12)/\eta,\qquad Q=2^{j_0},\qquad b\ge\max(b_0,\,40/\eta)\ \text{ an integer.}
\]
By (a), \(\Phi(2^j)\ge u_j\to\infty\). Again we verify the conditions of Proposition~\ref{prop:criterion}. The constants \(C,c'\) may now also depend on \(\eta\) and \(A\).

\paragraph{The sequence of \(k\).} Let \(\mathcal L(k)=\log\Phi(2^k)\). It is nondecreasing, tends to infinity, and \(\mathcal L(k)\le Ck\) for large \(k\) since \(\Phi(2^k)\le2^k\sum_dJ_d\). If \(\mathcal L(k)>4\mathcal L(k/2)\) for all large powers of two \(k\), then \(\mathcal L(k)\ge c'k^2\) for these \(k\), which is impossible. So \(\mathcal L(k)\le4\mathcal L(k/2)\) for infinitely many powers of two \(k\). We use large \(k\) of this kind. Then \(\mathcal L(k)\le4\mathcal L(s)\) for \(k/2<s\le k\).

\paragraph{Lengths.} Let \(h=(\log k)^4\), let \(B\) be the largest power of two that is at most \(k^b\), and \(E\) the largest power of two that is at most \((\log k)^q\). For \(s\in(k/2,k]\) and \(N=2^s\) put
\[
 D=\frac NE,\qquad D_0=\frac DB,\qquad L=\frac{D_0}B,\qquad n_1=\frac{k^{-5}}{J_L},\qquad M_1=\frac h{\alpha K_D}.
\]
Condition (i) and \(L\ge2^{k/4}\) hold for large \(k\). By (c), and since \(\log\Phi(D)\ge1\), \(u_{\log_2L}\le\Phi(L)\le\Phi(D)\le k^2u_{\log_2D}\). So \(J_L/J_D\le k^2D/L\le k^{2b+2}\), and
\begin{equation}\label{eq:ratio}
 M_1/n_1\le k^{2b+8}.
\end{equation}
Also \(n_1\le M_1\), as \(J_D\le\alpha^{-1}J_L\) by (b).

\paragraph{The choice of \(s\).} Let \(t=\lceil b\log_2k\rceil\), \(n=2^{-t}N\) and \(a_s=c_K(2^s)\). By Lemma~\ref{lem:excess}, \(a_s\) is nondecreasing and at most \(\lambda\Phi(2^s)\). Moreover \(a_s\ge c_K(1)=p_K>0\), since \(q_K(1)=0\) and double edges have positive density. So
\[
 \sum_{k/2<s\le k}\log\frac{a_s}{a_{s-t}}\le t\log\frac{a_k}{a_0}\le Ct\,\mathcal L(k),
\]
and for at least three quarters of these \(s\) the summand is at most \(Ct\mathcal L(k)/k\le Ct\mathcal L(s)/s\). For these \(s\), by \(1-e^{-x}\le x\) and (c),
\begin{equation}\label{eq:good2}
 c_K(N)-c_K(n)\le a_s\log\frac{a_s}{a_{s-t}}\le\frac{Ct\,\Phi(2^s)\mathcal L(s)}s\le C(\log k)^{A+1}u_s .
\end{equation}

By (b), \(n_1\) as a function of \(s\) satisfies \(n_1(s')\ge\alpha2^{\eta(s'-s)}n_1(s)\) for \(s'\ge s\). So if a cluster size lies in \([n_1,M_1)\) for \(s\) and for \(s'\ge s\), then \(\alpha2^{\eta(s'-s)}\le k^{2b+8}\) by \eqref{eq:ratio}, and \(s'-s\le C\log k\). Hence the sum over \(s\) of \(\Pp(n_1\le|\cl_0|<M_1)\) is at most \(C\log k\), and for more than half of the \(s\)
\begin{equation}\label{eq:good3}
 \Pp(n_1\le|\cl_0|<M_1)\le C(\log k)/k .
\end{equation}
Fix \(s\in(k/2,k]\) with \eqref{eq:good2} and \eqref{eq:good3}.

\paragraph{Condition (ii).} The second part is \eqref{eq:good3}. As \(\Phi(L)\le k^2u_{\log_2L}=k^2LJ_L\) by (c), Lemma~\ref{lem:window} gives \(\Pp(\chi(0)=1)\ge\theta-8\lambda n_1k^2J_L=\theta-8\lambda k^{-3}\).

\paragraph{Condition (iii).} Since \(u_s=NJ_N\), the last term in \eqref{eq:one} is at most \(C(\log k)^{A+1}J_N/U\).

Let \(D_0\le d<D\). Take \(M=h/K_d\), which is at most \(M_1\) by (b), and \(U=K_d/h^2\). The first three terms in \eqref{eq:one} are at most \(4/h\), \(Ch^{-1/2}=C(\log k)^{-2}\) and \(k^{-b}\). By (b) the last is at most
\[
 C(\log k)^{A+1}h^2\,\frac{J_N}{J_d}\le C(\log k)^{A+9}\Bigl(\frac DN\Bigr)^\eta\le C(\log k)^{A+9-q\eta}=C(\log k)^{-3}.
\]
So \(\beta(d)\le C(\log k)^{-2}\).

Let \(Q\le d<D_0\). Then \(K_d\ge\alpha K_{D_0}\) by (b). Take
\[
 M=k^{\eta b/4}/K_{D_0},\qquad U=k^{-\eta b/4}/M=k^{-\eta b/2}K_{D_0}\le K_d/2 .
\]
By (b), \(K_D\le Ck^{-\eta b}K_{D_0}\), so \(M\le M_1\) for large \(k\). The first three terms in \eqref{eq:one} are at most \(4k^{-\eta b/4}\), \(Ck^{-\eta b/8}\) and \(k^{-b}\), and the last is at most
\[
 C(\log k)^{A+1}k^{\eta b/2}\frac{J_N}{J_{D_0}}\le C(\log k)^{A+1}k^{\eta b/2}\Bigl(\frac{D_0}N\Bigr)^\eta\le C(\log k)^{A+1}k^{-\eta b/2}.
\]
Since \(\eta b/8\ge5\), \(\beta(d)\le k^{-4}\).

\paragraph{Condition (iv).} Let \(j\ge s\). Then \(\log k\le\log(2j)\le2\log j\), and by (a)
\[
 u_j\,D/N\ge\alpha(\log j)^{5+q}(\log k)^{-q}\ge c'(\log j)^5 .
\]
So all conditions hold with a suitable \(C_0\), and Theorem~\ref{thm:regular} follows from Proposition~\ref{prop:criterion} and Corollary~\ref{cor:finite}.\qed

\begin{remark}\label{rem:limit}
As written, the proof needs that \(u_j\) grows faster than \((\log j)^2\). The choice of a good scale costs a factor of at least order \(\log k\), see \eqref{eq:good1} and \eqref{eq:good2}, so the last term in \eqref{eq:one} is small only if \(D/N\) is much smaller than \(1/\log k\). On the other hand, at scale \(2^s\) two neighbouring blocks fail to join with probability about \(\exp(-cu_sD/N)\). These probabilities have to be summable over \(s\), so \(u_sD/N\) must be at least of order \(\log s\). The second reason alone rules out this method if \(u_j\) is of smaller order than \(\log j\).
\end{remark}

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}